\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixtieth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\en}{\mathcal E}
\newcommand{\mass}{\mathcal W}
\newcommand{\ph}{\Phi}
\newcommand{\crit}{a_*}
\newcommand{\ac}{\alpha_*}
\newcommand{\dlt}{\nabla}
\newcommand{\pair}{\mathcal B}
\newcommand{\tr}{\operatorname{Re}}
\hypersetup{pdftitle={CGI 60 — An Analytic Threshold for Equality of Discrete and Continuous Weighted Hardy Constants}}
\title[CGI 60 --- Weighted Hardy constants]{CGI 60 --- An Analytic Threshold for Equality of\\
Discrete and Continuous Weighted Hardy Constants}
\begin{document}
\begin{abstract}
For every real \(p>1\), we determine the range of \(\alpha\le0\)
on which the discrete Hardy inequality with weights \(n^\alpha\)
and \(n^{\alpha-p}\) has the same sharp constant
\(((p-1-\alpha)/p)^p\) as its continuous counterpart.
This range is a single interval \([\alpha_*(p),0]\).
The endpoint lies in \((-1,0)\), depends real analytically on
\(p\) and tends to zero as \(p\) decreases to one.
At the endpoint, increasing any one coefficient on the right
invalidates the inequality. Above the endpoint, all coefficients
can be increased simultaneously by suitable positive amounts.
We normalize the difference equation to obtain a recursion
that is strictly increasing in the shooting parameter and match
its orbit to a unique solution near infinity. Two independent
integer computations enclose the endpoint in intervals of length
\(10^{-20}\) for eleven values of \(p\).
\end{abstract}
\maketitle

\section{The coincidence problem}

At \(p=2\), decreasing the weight exponent by one millionth
can invalidate the continuous Hardy bound on the integer lattice.
Write \(A_{\alpha,2}\) for the sharp discrete constant and
\(H_{\alpha,2}=((1-\alpha)/2)^2\) for its continuous counterpart.
Theorem~\ref{main} and Proposition~\ref{digits} give the exact comparisons
\[
\begin{aligned}
 \alpha&=-0.330792 & A_{\alpha,2}&=H_{\alpha,2}=0.442751836816,\\
 \alpha&=-0.330793 & A_{\alpha,2}&<H_{\alpha,2}=0.44275250221225.
\end{aligned}
\]
The two exponents straddle the unique transition point
\[
 -0.33079236282994913586 < \ac(2) < -0.33079236282994913585 .
\]
For every real \(p>1\), the constants agree from the transition
point up to zero. Once the bound fails, it fails at every smaller
exponent.

For \(p>1\) and \(\alpha\le0\), set
\[
 \beta=p-1,\qquad b=\frac{\beta}{p},\qquad
 a=\frac{\beta-\alpha}{p}.
\]
Thus \(a\ge b\). For a complex sequence with \(u_0=0\), put
\[
 \dlt u_n=u_n-u_{n-1},\qquad
 \en(u)=\sum_{n\ge1}n^\alpha|\dlt u_n|^p,\qquad
 \mass(u)=\sum_{n\ge1}n^{\alpha-p}|u_n|^p .
\]
Write \(A_{\alpha,p}=\inf_{u\ne0}\en(u)/\mass(u)\), with the
infimum taken over finitely supported sequences. The continuous
constant is \(a^p\). Indeed, integrating the derivative of
\(x^{-pa}\) against \(|u|^p\) and applying H\"older gives
\(a^p\int x^{\alpha-p}|u|^p\le\int x^\alpha |u'|^p\)
on \(C_c^1(0,\infty)\). A function equal to \(x^a\) on \([1,R]\),
cut off smoothly on \([1/2,1]\) and \([R,2R]\), gives sharpness
as \(R\to\infty\).

Barki~\cite[p.~21]{B} posed the coincidence problem for
\(\alpha<0\). Put \(C_p=\{\alpha\le0:A_{\alpha,p}=a^p\}\).

\begin{thm}\label{main}
For every \(p>1\) there is a unique \(\ac(p)\in(-1,0)\) such that
\[
 C_p=[\ac(p),0],\qquad
 A_{\alpha,p}<a^p\quad(\alpha<\ac(p)).
\]
The function \(\ac\) is real analytic on \((1,\infty)\), and
\(\lim_{p\downarrow1}\ac(p)=0\).
\end{thm}

\begin{thm}\label{critical}
At \(\alpha=\ac(p)\) no coefficient of
\(\sum_{n\ge1}a^p n^{\alpha-p}|u_n|^p\) can be increased, with
the others fixed, while preserving the bound by \(\en(u)\)
on finite support. Equality at finite energy forces \(u=0\).
If \(\ac(p)<\alpha\le0\), there are \(0<\eps_n\le 1/n\) such that
\begin{equation}\label{gain}
 \en(u)\ge a^p\sum_{n\ge1}(1+\eps_n)n^{\alpha-p}|u_n|^p
\end{equation}
for all \(u\) of finite energy.
\end{thm}

\subsection*{Prior results}
Barki~\cite[Theorem~4.6 and Proposition~4.11]{B} proved the
nonnegative range away from \(p-1\) and strict loss for
\(\alpha\le-1\). For \(\alpha=0\) a strict weight improvement
appears in Fischer, Keller and Pogorzelski~\cite{FKP}.
Theorem~3 of \v Stampach and Waclawek~\cite{SW} uses
\((n+1)^{\alpha-p}\) on the right for \(\alpha<0\).
The observation following their equation~(1.10) suggests failure
for every negative exponent with the unshifted weight.
Theorem~\ref{main} locates the full range of validity for that weight.

Two reports catalogued under Eriksson~\cite{E2,E} give bounds on
the transition for \(p=2\) and \(p\in\{3/2,3,4\}\), respectively.
The bounds reported in \cite{E2} already separate \(-33/100\)
from \(-1/3\) at \(p=2\). The second report gives a general
positive-solution criterion, a Riccati formulation, cutoff
estimates and a second-order tail analysis. In particular
\cite[Theorem~1.1 and Corollary~1.2]{E} separate the two regimes
outside explicit short intervals for the three exponents.
The interval assertion for \(C_p\) and the strict negativity of
its endpoint for every \(p>1\) are isolated in
\cite[Conjecture~7.1 and Remark~7.2]{E}.
Theorem~\ref{main} proves both assertions and the conjectured
limit as \(p\downarrow1\). It strengthens the proposed continuity
of \(\ac\) to real analyticity. The strict decrease of \(\ac\)
and the existence of its limit as \(p\to\infty\) remain open here.

Our argument varies \(a\) at fixed \(p\). A uniform lower bound
on the derivative of the normalized recursion excludes gaps
in \(C_p\). The derivative in the state variable is
\(1+O(n^{-2})\) on the critical tail. This summable error
gives both the strict endpoint position and transversality
of the analytic matching equation. Theorems~\ref{main} and~\ref{critical}
use no numerical input from Section~\ref{num}.

\section{A monotone normalization}\label{shoot}

The test sequence \(u_n=n^a\) for \(1\le n\le N\), followed
by a linear descent from \(N^a\) to zero at \(2N\), gives
\begin{equation}\label{upper}
 A_{\alpha,p}\le a^p .
\end{equation}
In fact \(\alpha+pa-p=-1\), so the first part contributes
\(\sum_{n=1}^N 1/n\) to \(\mass\) and \(a^p\sum_{n=1}^N1/n+O(1)\)
to \(\en\). Each transition sum is \(O(1)\).

Set \(g_0=0,\ g_1=1,\ t_n=g_n-g_{n-1}\) and
\(j_n=n^\alpha t_n^\beta\). Starting at \(j_1=1\), define
\begin{equation}\label{flux}
 j_{n+1}=j_n-a^p n^{\alpha-p}g_n^\beta,\qquad
 t_{n+1}=\bigl((n+1)^{-\alpha}j_{n+1}\bigr)^{1/\beta},
 \qquad g_{n+1}=g_n+t_{n+1}.
\end{equation}
Stop before taking a power if \(j_{n+1}\le0\). The variables
\(x_n=ag_n/(nt_n)\) give
\begin{align}
 x_1&=a,\qquad \frac{j_{n+1}}{j_n}=1-\frac{a x_n^\beta}{n},\notag\\
 x_{n+1}&=\ph_n(x_n;p,a),\qquad
 \ph_n(x;p,a)=\frac{a}{n+1}
 +\left(1+\frac1n\right)^{-pa/\beta}
   \frac{x}{(1-a x^\beta/n)^{1/\beta}}.                  \label{phi}
\end{align}
The domain of \(\ph_n\) is \(x>0,\ a x^\beta<n\).

\begin{lem}\label{survive}
One has \(A_{\alpha,p}=a^p\) if and only if \eqref{flux} never
stops.
\end{lem}
\begin{proof}
If the flux stays positive, convexity with the masses
\(g_{n-1}\) and \(t_n\) gives
\begin{equation}\label{conv}
 \frac{|u_n|^p}{g_n^\beta}
 \le\frac{|u_{n-1}|^p}{g_{n-1}^\beta}
       +\frac{|\dlt u_n|^p}{t_n^\beta}.
\end{equation}
The first term on the right is zero at \(n=1\).
Multiply by \(j_n\) and sum to \(M\). Summation by parts gives
\[
 \sum_{n=1}^M n^\alpha|\dlt u_n|^p
 \ge\sum_{n=1}^M\frac{j_n-j_{n+1}}{g_n^\beta}|u_n|^p
       +j_{M+1}\frac{|u_M|^p}{g_M^\beta}.
\]
The coefficients in the sum are \(a^p n^{\alpha-p}\), and the
last term is nonnegative. Letting \(M\to\infty\) proves the
inequality also at finite energy. Apply \eqref{upper}.

If \(j_{N+1}\le0\), summation by parts gives
\[
 \sum_{n=1}^N n^\alpha t_n^p
 =\sum_{n=1}^{N-1}a^p n^{\alpha-p}g_n^p+j_Ng_N
 \le\sum_{n=1}^N a^p n^{\alpha-p}g_n^p.
\]
Continue the sequence from \(g_N\) constantly to \(M>N\), then
linearly to zero at \(2M\). The extra energy is
\(O(M^{1+\alpha-p})=o(1)\), whereas the additional mass at
\(N+1\) alone is positive and independent of \(M\).
For large \(M\) this proves strict loss, even if \(j_{N+1}=0\).
\end{proof}

\begin{lem}\label{monotonic}
For \(a\ge b\), the map in \eqref{phi} is strictly increasing
in each of \(x,a\) and strictly convex in \(x\). With
\(\ell=\log(1+1/n)\),
\begin{align}
 \partial_x\ph_n&=(1+1/n)^{-pa/\beta}
                   (1-a x^\beta/n)^{-p/\beta},         \label{dx}\\
 \partial_a\ph_n&\ge
 \frac{1-\big((1+1/n)^\alpha(n\ell)^p\big)^{1/\beta}}{n+1}>0 .
                                                               \label{da}
\end{align}
\end{lem}
\begin{proof}
Differentiation gives \eqref{dx}, which increases strictly in
\(x\). Put \(v=\ph_n-a/(n+1)\). At fixed \(x\),
\[
 \partial_a\ph_n=\frac1{n+1}
       +\frac{(1+1/n)^{pa}v^p/n-p\ell v}{\beta}.
\]
The minimum over \(v\ge0\) occurs where
\(v^\beta=n\ell(1+1/n)^{-pa}\).
Substitution gives \eqref{da}, since \(\alpha=\beta-pa\le0\)
and \(n\ell<1\).
\end{proof}

\begin{lem}\label{escape}
The recursion survives precisely when \(x_n<1\) at every step.
If any defined \(x_n\ge1\), the flux stops in finite time.
\end{lem}
\begin{proof}
If all defined values are below one, then \(a=x_1<1\),
so every outgoing flux is positive. Conversely, whenever
\(x=1\) is in the domain,
\[
 \ph_n(1;p,b)=\frac{b+n(1-b/n)^{-1/\beta}}{n+1}>1
\]
by strict convexity of \(s\mapsto(1-s)^{-1/\beta}\) and
\(b+b/\beta=1\). Lemma~\ref{monotonic} gives
\(\ph_n(1;p,a)>1\), and \eqref{dx} gives
\(\partial_x\ph_n(1;p,a)>1\) since
\(-\log(1-a/n)>a\log(1+1/n)\).
Thus an orbit that reaches one is strictly increasing thereafter
as long as it survives.

Suppose such an orbit survives forever. If bounded, it converges
to a number strictly greater than one. Uniformly on compact
subintervals of \(x>0\),
\begin{equation}\label{taylor}
 \ph_n(x)=x+\frac{a}{\beta n}(x^p-px+\beta)+O(n^{-2}).
\end{equation}
The parentheses are strictly positive for \(x>1\), contradicting
convergence by comparison with the harmonic series.
If the orbit is unbounded, it tends to infinity. Dropping the
first summand of \eqref{phi} gives, eventually,
\[
 x_{n+1}^{-\beta}\le(1+1/n)^{pa}(x_n^{-\beta}-a/n)
 \le x_n^{-\beta}-a/(2n).
\]
The last step uses \(x_n^{-\beta}=o(1)\). This contradicts
positivity.
\end{proof}

\section{The endpoint is strictly interior}\label{band}

\begin{lem}\label{comparison}
At \(a=b\) the orbit satisfies \(x_n<1\) for every \(n\).
There is a sequence \(y_1=b,\ y_n<1\) with
\(y_{n+1}>\ph_n(y_n;p,b)\).
\end{lem}
\begin{proof}
Use \(G_n=n^b\), \(T_n=G_n-G_{n-1}\). We establish the strict
comparison from the unweighted inequality of \cite{FKP}
directly. For \(s>1\) let \(U\) be uniform on \([0,1]\),
\(X=(s-U)^{-1/p}\) and
\(T(s)=s^b-(s-1)^b=b\E X\). Then
\begin{align*}
 -(T^\beta)'(s)
   &=b^p(\E X)^{\beta-1}\E X^{p+1}\\
   &\ge b^p(\E X)^{2p-1}
    \ge b^p(s-1/2)^{-1-b}.
\end{align*}
Here Jensen's inequality applies first to \(X^{p+1}\) and then
to \((s-U)^{-1/p}\). Integrating on \([n,n+1]\) and using strict
convexity of \(s\mapsto(s-1/2)^{-1-b}\) gives
\[
 T_n^\beta-T_{n+1}^\beta>b^p n^{-1-b}
       =b^p n^{-p}G_n^\beta.
\]
For \(n=1\) take a limit from the right. Consequently the true
next flux for \(G\) is positive and smaller than the prediction
in \eqref{flux} based on \(G_n,T_n\). The ratio
\(y_n=bG_n/(nT_n)\) therefore satisfies the strict recurrence
inequality. It is below one by strict concavity of \(s^b\).
Induction gives \(x_n(b)<y_n\) for \(n\ge2\).
\end{proof}

Fix \(p\) and write \(x_n(a)\) for the orbit in \eqref{phi}.
Let \(a_1=1\). For \(N\ge2\) there is a unique
\begin{equation}\label{roots}
 a_N\in(b,a_{N-1})\quad\text{with}\quad x_N(a_N)=1 .
\end{equation}
Indeed, for \(b\le a<a_{N-1}\) all previous terms are below
one by induction, and \(x_N\) is continuous and strictly
increasing by Lemma~\ref{monotonic}. It starts below one.
For \(N=2\) it tends to infinity as \(a\uparrow1\).
For \(N>2\) its right limit is
\(\ph_{N-1}(1;p,a_{N-1})>1\).

Put \(\crit=\lim_N a_N\). Then \(b\le\crit<1\) and
\(x_n(\crit)<1\) for every fixed \(n\), because \(\crit<a_n\).
If \(a>\crit\), choose \(N\) with \(a\ge a_N\).
The orbit either stops, reaches one before \(N\), or has
\(x_N(a)\ge1\) by monotonicity. Lemmas~\ref{survive}
and~\ref{escape} now give
\begin{equation}\label{interval}
 A_{\alpha,p}=a^p\quad\Longleftrightarrow\quad b\le a\le\crit .
\end{equation}

\begin{lem}\label{thin}
One has \(b<\crit<1\). For sufficiently large \(K=K(p)\)
and all sufficiently large \(n\),
\[
 1-K/n<x_n(\crit)<1 .
\]
\end{lem}
\begin{proof}
Expanding at \(1/n=0\), uniformly for \(b\le a\le1\), gives
\begin{equation}\label{c}
 \ph_n(1)=1+\frac{c(p,a)}{n^2}+O(n^{-3}),\qquad
 c(p,a)=\frac{a(2-p+pa)}{2\beta}=\frac{a(1-\alpha)}{2\beta}>0 .
\end{equation}
By \eqref{dx}, \(\partial_x\ph_n=1+O_K(n^{-2})\) on
\(|x-1|\le K/n\). Fix \(K>\max_{b\le a\le1}c(p,a)\).
Then for large \(n\),
\begin{equation}\label{barrier}
 \ph_n(1-K/n)-(1-K/(n+1))=\frac{c(p,a)-K}{n^2}
                                 +O_K(n^{-3})<0.
\end{equation}
If the critical orbit were at or below this barrier at one
such \(n\), the next step would lie strictly below it. All these
finite values remain below one and the last strict inequality
persists on increasing \(a\) slightly. By \eqref{barrier} the
perturbed orbit then stays below one forever, contrary to
\eqref{interval}.

If \(\crit=b\), both \(y_n\) of Lemma~\ref{comparison} and
\(x_n(b)\) lie in this band eventually. Their gap is positive
from \(n=2\) on. By convexity each step multiplies it by at
least \(\partial_x\ph_n(x_n(b);p,b)\).
The product of these positive factors has a strictly positive
limit since they equal \(1+O(n^{-2})\) eventually. The gap
therefore cannot tend to zero, a contradiction.
\end{proof}

It follows that \(\ac(p)=\beta-p\crit(p)\) belongs to \((-1,0)\).
The limit at one follows from the indicator test in
\cite[proof of Proposition~4.11]{B}. In fact, for fixed \(d>0\)
the sequence \(\mathbf1_{[1,N]}\) gives
\[
 A_{-d,p}\le\lim_{N\to\infty}
       \frac{1+(N+1)^{-d}}{\sum_{n=1}^N n^{-p-d}}
       =\frac{1}{\zeta(p+d)}.
\]
As \(p\downarrow1\) this tends to a value strictly less than \(d\),
since \(\sum_{n\ge1}n^{-1-d}>\int_1^\infty x^{-1-d}\dd x=1/d\).
The continuous constant tends to \(d\). Thus \(-d<\ac(p)<0\)
for all \(p\) sufficiently close to one.

\section{Analytic matching at infinity}\label{anal}

Fix \(p_0>1\) and \(a_0=\crit(p_0)\).
We first select a tail without imposing the initial value
\(x_1=a\). Take \((p,a)\) complex in a small closed polydisc
about \((p_0,a_0)\). All powers of variables close to one are
defined by the logarithm vanishing at one. On a neighborhood
of \(x=1,\ 1/n=0\), formula \eqref{phi} is jointly holomorphic
in \(x,1/n,p,a\).

\begin{lem}\label{tail}
For some \(K,N\) there is a unique sequence
\((Y_n(p,a))_{n\ge N}\) with
\[
 |Y_n-1|\le K/n,\qquad Y_{n+1}=\ph_n(Y_n;p,a).
\]
Each term is holomorphic on the interior of the polydisc, and
\begin{equation}\label{Y}
 Y_n=1-c(p,a)/n+O_K(n^{-2})
\end{equation}
uniformly there. For real parameters near the center,
\(0<Y_n<1\) and \(\partial_a Y_N\le0\).
\end{lem}
\begin{proof}
Enlarge the constant \(K\) of Lemma~\ref{thin} if necessary
to exceed \(\sup |c|\) on the polydisc. On the closed ball
\(\sup_{n\ge N}n|Y_n-1|\le K\), use the metric given by the
weighted supremum norm on differences. This space is complete.
The double zero of \(x^p-px+\beta\) at one in \eqref{taylor}
and \eqref{c} give, uniformly for \(|y-1|\le K/j\),
\[
 \ph_j(y)-y=\frac{c(p,a)}{j^2}+O_K(j^{-3}),\qquad
 \partial_x\ph_j(y)-1=O_K(j^{-2}).
\]
Define
\[
 (\mathcal H Y)_n=1-\sum_{j=n}^\infty\big(\ph_j(Y_j)-Y_j\big).
\]
Since \(\sum_{j\ge n}j^{-2}=1/n+O(n^{-2})\), the map preserves
the ball for large \(N\). Its Lipschitz constant is bounded by
\(C_K\sup_{n\ge N} n\sum_{j\ge n}j^{-3}=O_K(1/N)\).
Thus it has a unique fixed point. Every orbit in the ball is
a fixed point by telescoping, and every fixed point satisfies
the recursion by subtraction.

Starting with the constant sequence one, the iterates have
holomorphic coordinates by uniform convergence of the defining
sums. The iterates converge uniformly, which proves holomorphy.
The first expansion gives \eqref{Y}. For real parameters shrink
the polydisc so that \(c\) is bounded below by a positive constant
on the real slice. Increasing \(N\) if needed gives \(0<Y_n<1\).

On a smaller polydisc the Cauchy estimate gives
\(\partial_aY_n=O(1/n)\). At real points with \(b<a<1\),
\[
 \partial_aY_{n+1}
 =\partial_x\ph_n(Y_n)\partial_aY_n+\partial_a\ph_n(Y_n).
\]
The additive term is positive by \eqref{da}. A positive derivative
at \(N\) would persist with a positive lower bound since the
product of the state derivatives converges to a positive number.
This contradicts decay.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
At \((p_0,a_0)\) the critical orbit is in the ball by
Lemma~\ref{thin}. Thus \(x_N(p_0,a_0)=Y_N(p_0,a_0)\).
All the finite steps are analytic near this point.
By \(x_1=a\), \eqref{dx} and \eqref{da},
\[
 \partial_a(x_N-Y_N)>0 .
\]
The implicit function theorem gives a local real analytic
solution \(a=A(p)\) of \(x_N=Y_N\). By continuity all its finite
initial terms stay below one. Its later terms equal \(Y_n<1\).

Fix such a real \(p\) and increase \(a\) slightly. If the new
orbit stays below one, its positive gap over \(Y_N\) at step \(N\)
is multiplied at each subsequent step by at least
\(\partial_x\ph_n(Y_n;p,A(p))\), by parameter monotonicity and
convexity. These factors have a positive limiting product.
Since \(Y_n\to1\), this is impossible. Hence \(A(p)=\crit(p)\)
by \eqref{interval}. This proves analyticity at every \(p_0>1\).
\end{proof}

\begin{prop}\label{slow}
For fixed \(p>1\), \(d_\infty=\lim_n \partial_a x_n(p,\crit)\)
exists in \((0,\infty)\), and the roots \eqref{roots} satisfy
\[
 a_N-\crit=\frac{c(p,\crit)+o(1)}{d_\infty N}.
\]
\end{prop}
\begin{proof}
For \(\crit\le a\le a_N\) and \(n\le N\), the orbit is between
\(x_n(\crit)\) and one. For \(n<N\), its derivative
\(d_n=\partial_a x_n\) satisfies
\(d_{n+1}=A_n d_n+B_n\), with
\[
 A_n=\partial_x\ph_n(x_n)=1+O(n^{-2}),\qquad
 B_n=\partial_a\ph_n(x_n)=O(n^{-2}).
\]
Both are positive. The estimates hold uniformly for large \(n\)
by the same expansions on the band, differentiating at fixed
\(x\). Finite initial portions are bounded for large \(N\)
by continuity at \(\crit\). Iteration gives a uniform upper bound
for \(d_n\) and a strictly positive lower bound from the product
of the \(A_n\). Hence \(d_{n+1}-d_n=O(n^{-2})\).
This proves the limit at \(\crit\). On the shrinking intervals,
first fix an initial length \(J\), then use the uniform
\(O(1/J)\) bound for the subsequent change of the derivative.
It follows that \(d_N\to d_\infty\) uniformly there.
The mean value theorem applied to
\(1-x_N(\crit)=c(p,\crit)/N+O(N^{-2})\) proves the claim.
\end{proof}

\section{Criticality at one point of the interval}

\begin{proof}[Proof of Theorem~\ref{critical}]
At \(a=\crit\), \eqref{Y} gives
\[
 \frac{g_{n-1}}{g_n}=1-\frac{a}{nx_n}
                    =1-\frac an+O(n^{-2}).
\]
Summing logarithms yields \(g_n\sim Cn^a\) for some \(C>0\).
Consequently \(t_n\sim aCn^{a-1}\),
\(j_nt_n\sim (aC)^p/n\), and \(j_n g_{n-1}=O(1)\).
Equality at finite energy forces equality at every step of
\eqref{conv}, since all convexity defects and the final boundary
term are nonnegative. Strict convexity forces \(u\) to be a
multiple of \(g\), and \(\sum j_nt_n=\infty\) excludes every
nonzero multiple.

For criticality we give the logarithmic cutoff argument, related
to the estimates in \cite[Lemma~2.5]{E}. Take a smooth
\(0\le\eta\le1\), one on \((-\infty,0]\) and zero on \([1,\infty)\).
For \(N\ge2\) set \(\eta_0=1\) and
\[
 \eta_n=\eta\left(\frac{\log(n/N)}{\log N}\right),\quad
 u_n=g_n\eta_n,\qquad z_n=\dlt u_n/t_n \quad(n\ge1).
\]
Define
\[
 \pair(x,y)=|x|^p-|y|^p-p|y|^{p-2}\tr(\bar y(x-y)),
\]
taking the last term as zero if \(y=0\).
The equality \(t_nz_n+g_{n-1}\eta_{n-1}=g_n\eta_n\)
cancels the linear terms. Summation using \eqref{flux} gives
\[
 \en(u)-a^p\mass(u)=
 \sum_{n\ge1}j_n\big[t_n\pair(z_n,\eta_n)
           +g_{n-1}\pair(\eta_{n-1},\eta_n)\big].
\]
On a bounded set \(\pair(x,y)\le C_p'|x-y|^q\) with
\(q=\min(p,2)>1\). For \(p\ge2\) the Hessian is bounded.
For \(1<p<2\), bound the three terms directly when
\(|x-y|\ge|y|/2\). Otherwise use the Hessian bound
\(C|y|^{p-2}\) along the segment.

The nonzero terms occur only at \(N<n\le N^2\), where
\[
 |\eta_n-\eta_{n-1}|\le C/(n\log N),\qquad
 |z_n-\eta_n|=\frac{g_{n-1}}{t_n}|\eta_n-\eta_{n-1}|
     \le C/\log N.
\]
Thus the energy difference is
\(O((\log N)^{-q}\sum_{N<n\le N^2}(1/n+1/n^q))
=O((\log N)^{1-q})\).
It tends to zero while \(u_n=g_n>0\) eventually at every fixed
\(n\). Any increase of a single coefficient is impossible.

Next take \(b\le a<a'<\crit\), and let \(X_n=x_n(p,a')\).
To increase the coefficient at \(n\) by the relative amount
\(\eps_n\), replace \(a x^\beta/n\) in the denominator of
\eqref{phi} by \((1+\eps_n)a x^\beta/n\), leaving the other
factors unchanged. Call this map \(\widehat\ph_n\).
Since \(\ph_n(X_n;p,a)<X_{n+1}\), continuity permits
\(0<\eps_n\le1/n\) small enough to keep the denominator positive
and \(\widehat\ph_n(X_n)<X_{n+1}\). Each modified map increases
in \(x\). Starting at \(a<X_1\) therefore produces a positive
flux for all time. The summation of \eqref{conv} with this
flux proves \eqref{gain}.
\end{proof}

\section{Two-sided certificates}\label{num}

\begin{prop}\label{digits}
For each \(p\) in Table~\ref{values}, the displayed rational
number \(r_p\) satisfies
\begin{equation}\label{digits0}
 -r_p-10^{-20}<\ac(p)<-r_p .
\end{equation}
\end{prop}

\begin{table}[ht]
\centering
\caption{Lower endpoints for \(-\ac(p)\). Each interval is open
and has length \(10^{-20}\).}\label{values}
\begin{tabular}{@{}rl@{}}
\toprule
\(p\) & \(r_p\)\\
\midrule
\(9/8\) & \(0.17371842154754374323\)\\
\(5/4\) & \(0.22913990072215987304\)\\
\(3/2\) & \(0.28391090723876262028\)\\
\(2\) & \(0.33079236282994913585\)\\
\(5/2\) & \(0.35259372884546833094\)\\
\(3\) & \(0.36534401581747864729\)\\
\(4\) & \(0.37970147440107265264\)\\
\(5\) & \(0.38760614044546637091\)\\
\(8\) & \(0.39861598348278531217\)\\
\(12\) & \(0.40434376669496831253\)\\
\(16\) & \(0.40711309488461362005\)\\
\bottomrule
\end{tabular}
\end{table}

We give the finite operations for the computer-assisted proof.
The scripts in the supplement implement them using integer
and rational arithmetic. The table supplies all inputs.

\subsection{A comparison on the entire tail}
Replace \(1/n\) in \eqref{phi} by \(z\), and for \(P(0)=1\)
define
\begin{equation}\label{res}
 F_P(z)=\frac{az}{1+z}
 +(1+z)^{-pa/\beta}P(z)(1-azP(z)^\beta)^{-1/\beta}
 -P\left(\frac z{1+z}\right).
\end{equation}
If \(0<P(z)<1\) and \(F_P(z)<0\) throughout \(0<z\le1/N\),
an orbit with \(x_N<P(1/N)\) and all previous terms below
one stays below one. If \(F_P>0\) there and \(x_N>P(1/N)\),
the orbit must reach one or stop. Indeed, while it stays below
one its positive gap over the comparison sequence is multiplied
at each step by at least
\(\partial_x\ph_n(P(1/n))=1+O(n^{-2})\). This is incompatible
with \(P(1/n)\to1\), as in Lemma~\ref{thin}.

Adding \(d z^j\) to \(P\), \(j\ge1\), increases the coefficient
of \(z^{j+1}\) in \(F_P\) by \(jd\) and leaves all lower
coefficients unchanged. This follows from
\(\partial_x\ph_n=1+O(z^2)\) along \(x=1+O(z)\) and
\(z^j-(z/(1+z))^j=jz^{j+1}+O(z^{j+2})\).
Hence there is a unique \(P_0\) of degree at most \(m\), with
constant term one and \(F_{P_0}=O(z^{m+2})\).
Its linear coefficient is \(-c(p,a)\).
Take
\begin{equation}\label{param}
 N=512,\quad z_0=1/N,\quad m=16,\quad
 D=16^{16}/64,\quad R=1/16,\quad P_\pm=P_0\pm Dz^m.
\end{equation}
For the left endpoint of \eqref{digits0} use \(P_+\), and
for the right use \(P_-\), constructing \(P_0\) anew for
each parameter. The leading residuals are
\(\pm mD z^{m+1}\).

\subsection{Exact bounds for the residual}
For \(P=P_\pm\) write \(A(r)=\sum_j|P_j|r^j\),
\(W=A(R)\) and \(H=aRW^{\lceil\beta\rceil}\).
The finite checks below give \(W<2,\ H<1\).
On \(|z|\le R\) both \(P(z)\) and \(1-azP(z)^\beta\) are in
open discs centered at one of radius less than one.
Thus \(F_P\) is holomorphic there and bounded by
\[
 B=\frac{aR}{1-R}
 +W(1-R)^{-\lceil pa/\beta\rceil}(1-H)^{-\lceil1/\beta\rceil}
 +A(R/(1-R)).
\]
For coefficients \(f_j=[z^j]F_P\) through degree \(K=22\),
the Cauchy estimate bounds the absolute remainder after division
by \(z^{m+1}\), beyond its constant term, by
\begin{equation}\label{remainder}
 \sum_{j=m+2}^K |f_j|z_0^{j-m-1}
       +\frac{Bz_0^{K-m}}{R^{K+1}(1-z_0/R)}
 \quad(0<z\le z_0).
\end{equation}
In computing \(U=V^r\) with \(V_0=1\), use \(U_0=1\) and
\[
 kU_k=\sum_{j=1}^k((r+1)j-k)V_j U_{k-j},
\]
obtained from \(VU'=rV'U\). At step \(j=1,\ldots,m\)
append the coefficient \(-[z^{j+1}]F_P/j\) to the current
polynomial starting with \(P=1\). This constructs \(P_0\).
Add the signed offset in \eqref{param} and recompute \(F_P\).

On all 22 inputs, \texttt{certificate.py} gives \(W<2\),
\(H<1\),
\[
 \sum_{j=2}^m |P_j|z_0^{j-1}<c(p,a),\qquad
 f_0=\cdots=f_m=0,\qquad f_{m+1}=\pm mD .
\]
It bounds \eqref{remainder} by \(0.01676\,mD\).
These checks give \(0<P(z)<1\) and the required sign.
All the bounds are strict where required and depend continuously
on the parameter. More explicitly, \(F_{P_-}(z)/z^{m+1}\)
and \((1-P_-(z))/z\) extend jointly continuously to \(z=0\)
by the coefficient construction, with respective values
\(-mD\) and \(c(p,a)>0\). Their strict signs on \([0,z_0]\)
persist under a small change of \(a\).

\subsection{The finite orbit}
For the first \(N-1\) steps of \eqref{phi} take
\(S=2^{224}\), rounding down and up to multiples of \(1/S\).
For a positive rational \(A/B\) and integer \(k\ge1\), bound its
\(k\)th root by adjacent grid points using
\[
 u^k B\le AS^k<(u+1)^kB .
\]
This handles powers \(\beta,-1/\beta\) by taking integer powers
and reciprocals before extracting a root. For the factor with
exponent \(-pa/\beta\), use
\[
 \log(1+1/n)=2\sum_{j\ge0}
               \frac{(2n+1)^{-2j-1}}{2j+1}.
\]
The remainder is at most \(3/2\) times the first omitted term.
Stop when \((2n+1)^{2j+1}>16S\) for that term.
For \(v=(pa/\beta)\log(1+1/n)\), enclose \(\exp(-v/64)\)
at the interval endpoints using the alternating series through
order 48 and one extra grid unit below. The tests give
\(0<v/64<1/4\) and \(S<4^{49}49!\).
Six outward-rounded squarings finish the calculation.

The resulting intervals for all \(x_n\), \(1\le n\le N\),
are in \((0,1)\). At \(N\) their widths are at most \(10^{-60}\)
and the certified lower bounds are
\[
 \begin{array}{ll}
 x_N-P_+(z_0)\ge462\cdot10^{-25}
      &\text{at }\alpha=-r_p-10^{-20},\\
 P_-(z_0)-x_N\ge462\cdot10^{-25}
      &\text{at }\alpha=-r_p .
 \end{array}
\]
The first case gives strict loss. The second gives coincidence
also for slightly larger \(a\), by the strict signs on the
closed interval and continuity of the finite orbit.
This proves both strict inequalities in \eqref{digits0}.
\hfill\(\square\)

\subsection{An independent integer verification}
The program \texttt{flux.py} starts instead from \eqref{flux}
on a grid with denominator \(10^{140}\). It bounds
\(n^{-\alpha}\) by expanding \(\log n\) after reduction to
\([1,2]\) by powers of two, then using the positive exponential
series. For \(1\le x\le2\), the series for
\(2\operatorname{arctanh}((x-1)/(x+1))\) has remainder
at most \(9/8\) of its next term. For the exponential with
argument below seven the sum from term \(k\ge14\) onward is
at most twice that term. Integer root comparisons handle all
other powers. The 22 enclosures of \(x_N\) have widths at most
\(2\cdot10^{-135}\), each inside its corresponding first enclosure.

The program \texttt{tail\_check.py} constructs the polynomials
again by finite binomial sums using the implicit residual
\[
 G_P(z)=(1+z)^{pa}
 \left[P\left(\frac z{1+z}\right)-\frac{az}{1+z}\right]^\beta
 (1-azP(z)^\beta)-P(z)^\beta .
\]
When the bracket is positive, \(G_P\) has the opposite sign
to \(F_P\). More precisely \(G_P\) is \(-F_P\) times
an analytic factor with value \(\beta\) at zero, by taking
the divided difference of \(x^\beta\) near one. Thus the
coefficient correction at step \(j\) is now
\([z^{j+1}]G_P/(\beta j)\). Set
\(V=A(R/(1-R))+aR/(1-R)\). The checks \(W,V<2\) justify the
powers and give the bound
\[
 |G_P|\le(1+R)^{\lceil pa\rceil}V^{\lceil\beta\rceil}
             (1+aR W^{\lceil\beta\rceil})+W^{\lceil\beta\rceil}
       \qquad(|z|\le R).
\]
Using \eqref{remainder} for \(G_P\) with this bound and \(K=24\)
gives a remainder of at most \(0.016102\,\beta mD\)
against leading coefficient \(\mp\beta mD\).
The second computation reproduces every polynomial and every
strict comparison.

The source archive includes both implementations, their reference
outputs and the audit log. The instructions in \texttt{anc/README.txt}
also cover \texttt{anc/opening.py}, which checks the opening comparison
by rational arithmetic using the enclosure in Proposition~\ref{digits}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening comparison of two weight exponents that differ by one millionth and the release of both verification programs with their supporting files.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}